\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=30mm,right=30mm,top=28mm,bottom=28mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{microtype}
\usepackage{enumitem,fancyhdr,titlesec,needspace}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={An infinite-dimensional Banach space whose space of operators is reflexive},
  pdflang={en},pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Reflexivity of spaces of operators and compact approximation},
  pdfkeywords={spaces of operators, scalar-plus-compact, compact approximation property, projective tensor product}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathcal L}
\newcommand{\KK}{\mathcal K}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ptensor}{\widehat\otimes_{\pi}}
\newcommand{\WZ}{\mathfrak X}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}\,\nolinkurl{#1}}}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\etensor}{\widehat\otimes_{\varepsilon}}
\newcommand{\approp}{\mathcal A}
\newcommand{\calS}{\mathcal S}

\setlist[enumerate]{leftmargin=2.2em,topsep=4pt,itemsep=2pt,parsep=0pt}
\titleformat{\section}{\large\bfseries}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.0ex plus .6ex minus .4ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .3ex}{.65ex}
\AddToHook{env/theorem/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{4\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{4\baselineskip}}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries An infinite-dimensional Banach space\\[3pt]
whose space of operators is reflexive\par}
\vspace{10pt}
{\large Daniel Kmita \enspace and \enspace Carlos Lizama\par}
\end{center}

\begin{abstract}
We construct, over either scalar field, an infinite-dimensional separable reflexive Banach space $Y$ for which the space $\LL(Y)$ of all bounded operators on $Y$ is reflexive. Both $Y\ptensor Y^*$ and $Y\etensor Y^*$ are reflexive, answering both parts of a question of Holub from 1971. Among infinite-dimensional separable reflexive spaces with the scalar-plus-compact property, reflexivity of the operator space is equivalent to failure of the compact approximation property. We obtain such a failure inside every infinite-dimensional closed subspace of the real Wang--Zhu space by proving that each contains almost isometric copies of all finite-dimensional cubes. The tensor representing the scalar character is a nonzero weak limit of elementary tensors with both factors weakly null. We also determine the weak closure of the elementary tensors in the projective tensor product of any two Banach spaces.
\end{abstract}
\smallskip
\noindent{\footnotesize\textbf{Keywords}\quad Spaces of operators, compact approximation property, scalar-plus-compact property, tensor products, finite representability.\par}
\smallskip
\noindent{\footnotesize\textbf{Mathematics Subject Classification (2020)}\quad Primary 46B28. Secondary 46B07, 46B10, 46M05, 47B07.\par}

\section{Introduction}

Can the space of all bounded operators on an infinite-dimensional Banach space be reflexive? In 1971 Holub \cite[Problem~III, p.~193]{Holub1971} asked whether a reflexive space $Y$ of infinite dimension could have a reflexive tensor product with its dual, for either the injective or the projective norm. The projective case is precisely the operator question, since
\[
                (Y\ptensor Y^*)^*=\LL(Y,Y^{**})=\LL(Y)
\]
when $Y$ is reflexive. We give an affirmative answer for both norms on the same space.

\begin{theorem}\label{main:existence}
For each $\F\in\{\R,\C\}$ there is an infinite-dimensional separable reflexive Banach space $Y$ over $\F$ such that $\LL(Y)$ is reflexive and
\begin{equation}\label{main:decomposition}
                  \LL(Y)=\F I_Y\oplus\KK(Y),
\end{equation}
where $\KK(Y)$ denotes the compact operators on $Y$. In particular,
\[
              \KK(Y),\qquad Y\ptensor Y^*,\qquad Y\etensor Y^*
\]
are all reflexive. Neither $Y$ nor $Y^*$ has the compact approximation property, and $Y$ is not superreflexive.
\end{theorem}

For reflexive spaces $E$ and $F$, it is classical that $\LL(E,F)$ is reflexive if every operator from $E$ to $F$ is compact. The converse, studied by Ruckle \cite{Ruckle}, Holub \cite{Holub1973} and Kalton \cite{Kalton1974}, was recorded as a conjecture by Collins and Ruess \cite[p.~63]{CollinsRuess}. Theorem~\ref{main:existence} disproves it already for $E=F$, with the identity as a noncompact operator. The question for a single space also appears in Dantas, Jung and Mart\'in \cite[p.~1]{DantasJungMartin} in connection with norm attainment.

\subsection*{Passing to a subspace}
The identity also explains why a space with a Schauder basis cannot serve as $Y$. Its partial sum projections are uniformly bounded and converge strongly to the identity. In a reflexive operator space some subsequence would converge weakly. Evaluation on vectors and functionals forces the weak limit to be the identity, whereas every weak limit of compact operators is compact.

Argyros and Haydon \cite{ArgyrosHaydon} constructed a space with the decomposition \eqref{main:decomposition} and dual isomorphic to $\ell_1$. They asked whether a reflexive space could have this decomposition, known as the \emph{scalar-plus-compact property}. Wang and Zhu \cite[Theorem~1.2]{WangZhu} have constructed a real reflexive space $\WZ$ with a bimonotone Schauder basis and a stronger property. For every infinite-dimensional closed real subspace $U\subseteq\WZ$,
\begin{equation}\label{main:wz}
           \LL(U,\WZ)=\R\,\iota_{U,\WZ}\oplus\KK(U,\WZ),
\end{equation}
where $\iota_{U,\WZ}$ denotes the inclusion. All references to \cite{WangZhu} are to version~1.

Thus $\LL(\WZ)$ cannot be reflexive, because $\WZ$ has a basis. Formula \eqref{main:wz}, however, allows us to pass to a subspace without losing control of the operators. We use this freedom to change the approximation properties of the space.

\begin{theorem}\label{main:hereditary}
Every infinite-dimensional closed real subspace $U$ of $\WZ$ contains an infinite-dimensional closed subspace $Y$ satisfying Theorem~\ref{main:existence} over $\R$. Its complexification $Y_{\C}$ satisfies the same conclusions over $\C$.
\end{theorem}

\subsection*{The scalar character}
Let $E$ be infinite dimensional, separable and reflexive. Every continuous linear functional on $\KK(E)$ is represented by a tensor in $E\ptensor E^*$. If $E$ has the scalar-plus-compact property, only one functional remains to be accounted for on $\LL(E)$, namely
\[
                    \chi(\lambda I_E+K)=\lambda .
\]
Reflexivity of $\LL(E)$ is therefore equivalent to representability of $\chi$ by a tensor. Such a tensor separates the identity from the compact operators for the topology of uniform convergence on compact sets. Conversely, failure of approximation in this topology produces just such a tensor. This is the criterion proved in Section~\ref{sec:criterion}.

\subsection*{From blocks to a separating tensor}
Every infinite-dimensional closed subspace of $\WZ$ contains almost isometric copies of $\ell_\infty^m$ for every $m$. The key estimate, Lemma~\ref{cubes:intervals}, singles out the largest absolute interval sum of a sequence of coefficients. For arbitrarily large $N$ we construct successive blocks $w_1,\ldots,w_N$ such that, writing $S_N(a)=\max_{k\leq l}|\sum_{j=k}^l a_j|$, we have
\[
 N^{-1/4}S_N(a)\ \leq\
 \left\|\sum_{j=1}^N a_jw_j\right\|
 \ \leq\ C\bigl(N^{-1/4}S_N(a)+\sqrt N\,\norm{a}_\infty\bigr).
\]
To encode a coordinate $t$, we use a long run of $t$ followed by an equally long run of $-t$. Complete pairs cancel in every interval sum. A single run still detects the size of the largest coordinate. For fixed $m$ the runs can be made long enough to absorb the term $\sqrt N\,\norm{a}_\infty$. A further blocking argument reduces the distortion to $1+\varepsilon$.

The cubes provide a subspace on which finite tensors of trace one converge in projective norm while their values on every compact operator tend to zero. Their limit represents $\chi$. Section~\ref{sec:existence} deduces the main theorems from the cube theorem and this trace construction. We give the block estimates in Section~\ref{cubes:section} and the trace construction in Appendix~\ref{sec:trace}.

The tensor representing $\chi$ also answers a question of Rodr\'iguez and Rueda Zoca \cite[Question~3.9]{RodriguezRuedaZoca}. It is a nonzero weak limit of $y_n\otimes f_n$ with both factors weakly null. In Section~\ref{sec:consequences} we determine all such sequential limits and compute the full weak closure of elementary tensors for arbitrary pairs of spaces. Section~\ref{sec:operators} treats Arens regularity, strongly continuous semigroups and power-bounded operators.

\subsection*{Note added}
After this work was completed, the authors became aware of a preprint by Zhennuo Xiang~\cite{Xiang}. Xiang constructs an infinite-dimensional real Banach space $X$ on which every bounded operator attains its norm. In the course of the proof, he shows that $\LL(X)$ is reflexive and that $X$ has the scalar-plus-compact property \cite[Proposition~B and Section~5.3]{Xiang}. His example thus answers both parts of Holub's Problem~III. The corresponding reflexivity results over $\C$ follow by complexification. Combining formula~(2) in \cite{Xiang} with the biorthogonal sequence argument in the proof of Theorem~\ref{consequences:weak-tensors} below also gives a negative answer to Question~3.9 of Rodr\'iguez and Rueda Zoca \cite{RodriguezRuedaZoca}.

Xiang modifies the Wang--Zhu construction by replacing scalar coordinates with finite-dimensional blocks of increasing dimension. We work in the original Wang--Zhu space $\WZ$. The almost isometric copies of $\ell_\infty^m$ obtained in Theorem~\ref{cubes:main} allow us to find an infinite-dimensional subspace $Y$ with $\LL(Y)$ reflexive inside \emph{every} infinite-dimensional closed subspace of $\WZ$, as stated in Theorem~\ref{main:hereditary}.

\section{The scalar character and compact approximation}\label{sec:criterion}

Throughout this section $E$ is a separable reflexive Banach space over $\F$. We write $B_E$ and $S_E$ for its closed unit ball and unit sphere. Put $V=E\ptensor E^*$ and let $J\colon V\to V^{**}$ be the canonical embedding. We identify $V^*$ isometrically with $\LL(E)$ by
\begin{equation}\label{criterion:pairing}
                     \langle T,x\otimes f\rangle=f(Tx).
\end{equation}
Indeed, the dual of the projective tensor product consists of bounded bilinear forms on $E\times E^*$, and $E^{**}=E$. All duals over $\C$ consist of complex-linear functionals.

A space has the \emph{compact approximation property} (CAP) if, for every norm-compact subset $D$ and every $\varepsilon>0$, there is a compact operator $K$ on the space such that
\[
                      \sup_{x\in D}\norm{Kx-x}<\varepsilon.
\]
Requiring $K$ to have finite rank gives the \emph{approximation property} (AP). Neither definition imposes a common bound on the norms of the approximants.

\subsection{Restriction to the compact operators}

We first locate the possible obstruction to reflexivity in the annihilator of $\KK(E)$. The following representation, in the spirit of Feder and Saphar \cite{FederSaphar}, requires no approximation hypothesis.

\begin{lemma}\label{criterion:restriction}
The restriction map
\[
 R\colon V\longrightarrow\KK(E)^*,\qquad (Ru)(K)=\langle K,u\rangle,
\]
is onto. Every $\varphi\in\KK(E)^*$ has a representative $u\in V$ with $\norm{u}_\pi=\norm{\varphi}$.
\end{lemma}
\begin{proof}
Give both unit balls in $\Omega=B_E\times B_{E^*}$ their weak topologies. They are compact by reflexivity. For $K\in\KK(E)$ the function
\[
                        \widehat K(x,f)=f(Kx)
\]
is continuous on $\Omega$. In fact, if $(x_\alpha,f_\alpha)\to(x,f)$ there, then $Kx_\alpha\to Kx$ in norm, since the norm closure of $K(B_E)$ is compact and the weak and norm topologies agree on it. Thus
\[
 |\widehat K(x_\alpha,f_\alpha)-\widehat K(x,f)|
 \leq\norm{Kx_\alpha-Kx}+|(f_\alpha-f)(Kx)|\longrightarrow0 .
\]
Since $\norm{\widehat K}_\infty=\norm K$, Hahn--Banach and the Riesz representation theorem give a finite scalar measure $\mu$ on $\Omega$ such that
$\varphi(K)=\int\widehat K\,d\mu$ and $\norm\mu=\norm\varphi$.

Both $E$ and $E^*$ are separable. On either unit ball a norm-open set is a countable union of relatively weakly closed norm balls. Hence the two coordinate maps into the normed spaces are Borel measurable. The map $(x,f)\mapsto x\otimes f$ is therefore Borel measurable with values in the separable space $V$. Its Bochner integral
\[
                   u=\int_\Omega x\otimes f\,d\mu(x,f)
\]
exists and satisfies $\norm u_\pi\leq\norm\mu$. For a scalar measure this means integrating the product of the integrand and $d\mu/d|\mu|$ against $|\mu|$. Applying \eqref{criterion:pairing} under the integral gives $Ru=\varphi$. Contractivity of $R$ gives equality of the norms.
\end{proof}

\begin{proposition}\label{criterion:general}
With the annihilator taken in $\LL(E)^*$, one has the algebraic equality
\begin{equation}\label{criterion:sum}
                       V^{**}=J(V)+\KK(E)^\perp.
\end{equation}
Consequently $\LL(E)$ is reflexive if and only if $\KK(E)^\perp\subseteq J(V)$.
\end{proposition}
\begin{proof}
Given $\Phi\in V^{**}$, apply Lemma~\ref{criterion:restriction} to $\Phi|_{\KK(E)}$ and choose a representative $v$. Then $\Phi-Jv\in\KK(E)^\perp$. The last assertion follows since $V$ and $V^*=\LL(E)$ are reflexive simultaneously.
\end{proof}

\subsection{Separating the identity}

The sum in \eqref{criterion:sum} need not be direct. To understand the intersection, we ask when a tensor can vanish on every compact operator and still detect the identity.

\begin{lemma}\label{criterion:compact}
The space $E$ fails the CAP if and only if there exists $u\in V$ satisfying
\begin{equation}\label{criterion:witness}
            \langle I_E,u\rangle=1,\qquad
            \langle K,u\rangle=0\quad(K\in\KK(E)).
\end{equation}
\end{lemma}
\begin{proof}
Suppose first that $u$ satisfies \eqref{criterion:witness}. Write
$u=\sum_j x_j\otimes f_j$ with $\sum_j\norm{x_j}\norm{f_j}<\infty$ and omit zero terms. Choose $a_j>0$ tending to infinity sufficiently slowly that
\[
                    A=\sum_j a_j\norm{x_j}\norm{f_j}<\infty.
\]
For instance, choose successive tails on which the original sum is at most $2^{-k}$ and let $a_j=k$ between the $k$th and $(k+1)$st cutoffs, taking $a_j=1$ before the first. For a finite sum take all $a_j=1$. The points $y_j=x_j/(a_j\norm{x_j})$ form, together with zero, a norm-compact set $D$. For $T\in\LL(E)$,
\[
 |\langle T,u\rangle|
 \leq\sum_j a_j\norm{x_j}\norm{f_j}\norm{Ty_j}
 \leq A\sup_{x\in D}\norm{Tx}.
\]
Taking $T=I_E-K$ shows that the error of every compact approximant on $D$ is at least $1/A$.

Conversely, if the CAP fails, choose a compact set $D\subset E$ on which the infimum of the errors is positive. Equip $\Omega_D=D\times B_{E^*}$ with the norm topology in the first variable and the weak topology in the second. This time the function $H(T)(x,f)=f(Tx)$ is continuous for \emph{every} bounded operator $T$, since the functionals have norm at most one. Moreover,
\[
                     \norm{H(T)}_\infty=\sup_{x\in D}\norm{Tx}.
\]
Thus $H(I_E)$ has positive distance from the subspace $H(\KK(E))$ of $C(\Omega_D)$. Hahn--Banach and the Riesz representation theorem give a finite scalar measure $\mu$ whose integral is one on $H(I_E)$ and zero on $H(\KK(E))$. The Bochner integral $u=\int_{\Omega_D}x\otimes f\,d\mu(x,f)$ is well defined as in Lemma~\ref{criterion:restriction} and satisfies \eqref{criterion:witness}.
\end{proof}

\begin{corollary}\label{criterion:no-cap}
Let $E$ be infinite dimensional, separable and reflexive. If $\LL(E)$ is reflexive, then $E$ fails the CAP.
\end{corollary}
\begin{proof}
The identity lies outside the closed subspace $\KK(E)$. Hahn--Banach gives $\Phi\in\LL(E)^*$ vanishing on $\KK(E)$ with $\Phi(I_E)=1$. By Proposition~\ref{criterion:general} this functional has a tensor representative. Apply Lemma~\ref{criterion:compact}.
\end{proof}

\subsection{The case of a one-dimensional quotient}

\begin{theorem}\label{criterion:scalar}
Let $E$ be infinite-dimensional, separable and reflexive, and suppose that $\LL(E)=\F I_E\oplus\KK(E)$. The following are equivalent.
\begin{enumerate}
\item[\rm (i)] $\LL(E)$ is reflexive.
\item[\rm (ii)] $\KK(E)$ is reflexive.
\item[\rm (iii)] The character $\chi(\lambda I_E+K)=\lambda$ belongs to $J(V)$.
\item[\rm (iv)] $E$ fails the CAP.
\end{enumerate}
When these conditions hold, the tensor $u$ representing $\chi$ is unique and $\norm{u}_\pi=1$. When $E$ has the CAP, $V$ is quasi-reflexive of order one, that is, $\dim(V^{**}/J(V))=1$.
\end{theorem}

\begin{proof}
The equivalence of (i) and (ii) follows from the fact that $\KK(E)$ is a closed hyperplane in $\LL(E)$. Its annihilator is the line $\F\chi$, so Proposition~\ref{criterion:general} gives the equivalence of (i) and (iii). By the decomposition of each operator, a tensor represents $\chi$ precisely when it satisfies \eqref{criterion:witness}. Lemma~\ref{criterion:compact} now gives the equivalence of (iii) and (iv).

For the norm assertion, choose a dense sequence in $E^*$ and take $x_n\in S_E$ annihilated by its first $n$ terms. Then $x_n\rightharpoonup0$. For every compact $K$ we have
\[
       \norm{\lambda I_E+K}\geq\lim_n\norm{\lambda x_n+Kx_n}=|\lambda|.
\]
Taking $K=0$ gives $\norm{\chi}=1$. Since $J$ is an isometry, a representing tensor, when it exists, is unique and has norm one. If $E$ has the CAP, the line $\F\chi$ meets $J(V)$ only at zero. Hence \eqref{criterion:sum} becomes the direct sum $V^{**}=J(V)\oplus\F\chi$.
\end{proof}

\section{From finite cubes to reflexivity}\label{sec:existence}

Here is the geometric input. A \emph{block} of a basic sequence is a nonzero finite linear combination of its terms. Blocks are successive if the largest index used in each precedes the smallest index used in the next.

\begin{theorem}\label{cubes:main}
Let $E$ be an infinite-dimensional closed subspace of $\WZ$. For every $m\in\N$ and every $\varepsilon>0$ there is a linear map $U_m:\ell_\infty^m\to E$ with
\[
 \norm{t}_\infty\leq\norm{U_mt}\leq(1+\varepsilon)\norm{t}_\infty
 \qquad(t\in\R^m).
\]
If $E$ is generated by a normalized block sequence of the Wang--Zhu basis, the images of the unit vectors can be taken to be successive normalized blocks of that sequence.
\end{theorem}

We prove Theorem~\ref{cubes:main} in Section~\ref{cubes:section}. We first explain how this finite-dimensional statement leads to failure of approximation on a single closed subspace.

A space containing the cubes $\ell_\infty^m$ with uniformly bounded distortion has no finite cotype. Indeed, normalize the embeddings to have lower bound one and upper bound $C$. If the space had cotype $q<\infty$, applying the cotype inequality to the images of the coordinate vectors would give $m^{1/q}\leq C_q C$ for all $m$, since every signed sum has norm at most $C$.

The passage to a subspace without approximation properties belongs to the classical theory of Maurey--Pisier and Szankowski. For the formulation with failure of the CAP see Dodos, Lopez-Abad and Todorcevic \cite[p.~6, before Problem~8 in the preprint]{Dodos} and the references there. The distinction between AP and CAP is essential here. Our tensor must vanish on \emph{all} compact operators. Theorem~\ref{trace:construction} in Appendix~\ref{sec:trace} gives a direct construction from the cubes, including a compact set on which approximation fails.

\begin{proof}[Proof of Theorem~\ref{main:hereditary}]
\emph{The real space.}
Fix an infinite-dimensional closed real subspace $U$ of $\WZ$. By Theorem~\ref{cubes:main} the hypotheses of Theorem~\ref{trace:construction} hold in $U$, for instance with $C=2$. We obtain an infinite-dimensional closed subspace $Y\subseteq U$ and a tensor $u\in Y\ptensor Y^*$ such that
\[
               \langle I_Y,u\rangle=1,\qquad
               \langle K,u\rangle=0\quad(K\in\KK(Y)).
\]
In particular, $Y$ fails the CAP. It is separable and reflexive as a closed subspace of $\WZ$.

Let $\iota\colon Y\to\WZ$ be the inclusion. For $T\in\LL(Y)$, formula \eqref{main:wz} gives
\[
             \iota T=\lambda\iota+K,\qquad
             \lambda\in\R,\quad K\in\KK(Y,\WZ).
\]
Since $K=\iota(T-\lambda I_Y)$ takes its values in the closed subspace $Y$, it is compact as a map into $Y$. Hence $\LL(Y)=\R I_Y\oplus\KK(Y)$. The tensor $u$ represents the scalar character, and Theorem~\ref{criterion:scalar} gives reflexivity of $\LL(Y)$.

\smallskip\noindent
\emph{Complexification.}
Equip $Y_{\C}=Y+iY$ with the norm
\begin{equation}\label{existence:complex-norm}
 \norm{x+iy}_{\C}=\sup_{\theta\in\R}\norm{x\cos\theta-y\sin\theta}.
\end{equation}
This norm lies between $\max\{\norm x,\norm y\}$ and $\norm x+\norm y$, so $Y_\C$ is separable and reflexive. Every complex-linear $S\in\LL(Y_\C)$ is uniquely determined by its values on $Y$ and has the form
\begin{equation}\label{existence:complex-operator}
 S=A_\C+iB_\C,\qquad A=\Rea(S|_Y),\quad B=\Ima(S|_Y).
\end{equation}
Indeed, $A_\C(x+iy)=Ax+iAy$, and similarly for $B_\C$. Writing $A=aI_Y+K_1$ and $B=bI_Y+K_2$ gives
\[
               S=(a+ib)I_{Y_\C}+(K_1)_\C+i(K_2)_\C .
\]
The complexification of a compact real operator is compact, as is seen by taking convergent subsequences in the two real coordinates. Thus $Y_\C$ has the scalar-plus-compact property.

Formula \eqref{existence:complex-norm} gives $\norm{A_\C}=\norm A$, and similarly for $B$. Consequently
\[
              \max\{\norm A,\norm B\}\leq\norm S\leq\norm A+\norm B.
\]
It follows from \eqref{existence:complex-operator} that $\LL(Y_\C)$, viewed as a real Banach space, is isomorphic to $\LL(Y)\oplus\LL(Y)$ and hence reflexive. The compact set in \eqref{trace:no-cap} still witnesses failure of the CAP. Indeed, restricting a complex compact approximant to $Y$ and taking its real part gives a real compact approximant with no larger error on this set.

\smallskip\noindent
\emph{Dual spaces and tensor products.}
Let $Z$ denote either $Y$ or $Y_\C$, with its corresponding scalar field. Since $Z$ is reflexive, taking adjoints is a surjective linear isometry from $\LL(Z)$ onto $\LL(Z^*)$. Indeed, under $Z=Z^{**}$ each $S\in\LL(Z^*)$ is the adjoint of $S^*|_Z$. Thus $\LL(Z^*)$ is reflexive and Corollary~\ref{criterion:no-cap} applies to $Z^*$. The ideal $\KK(Z)$ is a closed hyperplane of $\LL(Z)$, and $Z\ptensor Z^*$ is reflexive by duality.

For the injective product, associate with $v=\sum_j z_j\otimes f_j$ the finite-rank operator $T_vx=\sum_j f_j(x)z_j$. Since $Z^{**}=Z$,
\[
 \norm v_\varepsilon
 =\sup_{g\in B_{Z^*},\,x\in B_Z}
       \left|\sum_j g(z_j)f_j(x)\right|=\norm{T_v}.
\]
Completion therefore identifies $Z\etensor Z^*$ isometrically with $\approp(Z)$, the norm closure of the finite-rank operators. This is a closed subspace of the reflexive space $\KK(Z)$. No density of finite-rank operators in $\KK(Z)$ is needed.

\smallskip\noindent
\emph{Failure of superreflexivity.}
Apply Theorem~\ref{cubes:main} to $Y$ itself. The complexifications of its cube embeddings have the same bounds by \eqref{existence:complex-norm}, since
\[
 \sup_{\theta\in\R}\max_j|\Rea(e^{i\theta}t_j)|=\norm t_\infty
 \qquad (t\in\C^m).
\]
On the unit sphere of each finite-dimensional subspace of $c_0$, coordinate truncations converge uniformly to the identity. Thus every such subspace embeds in a finite cube with arbitrarily small distortion. It follows that $c_0$ is finitely representable in $Z$, which precludes superreflexivity since $c_0$ is nonreflexive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:existence}]
Take $U=\WZ$ in Theorem~\ref{main:hereditary} and choose $Y$ or $Y_\C$ according to the scalar field.
\end{proof}

\begin{remark}
The Calkin algebras of $\WZ$ and $Y$ are both isometric to $\R$ by the norm computation in Theorem~\ref{criterion:scalar}. The difference lies in the position of the scalar character in the bidual of the projective tensor product. Since the basis of $\WZ$ gives the CAP, the character spans a complement to the canonical image of $\WZ\ptensor\WZ^*$ in its bidual. This tensor product is quasi-reflexive of order one. On $Y$ the character belongs to the canonical image, and $Y\ptensor Y^*$ is reflexive.
\end{remark}

\section{Almost isometric cubes in the Wang--Zhu space}\label{cubes:section}

We now prove Theorem~\ref{cubes:main}. All scalars in this section are real.
The proof turns on cancellation along a chain of functionals. We shall choose successive blocks $w_1,\dots,w_N$ and a chain whose $j$th functional takes the value one on $w_j$ and vanishes on the others. Restricting the chain to an interval then measures a sum of consecutive coefficients. The main point is to show that \emph{every} chain is controlled by these same interval sums, up to an error of order $\sqrt N$ for coefficients in $[-1,1]$. The precise estimate is Lemma~\ref{cubes:intervals}. Long runs of opposite coefficients will then give the cubes.

\subsection{The norm and the coding of chains}

We recall the data from \cite[Sections~2 and~4]{WangZhu}. There are two ordered index sets. The coordinates of a vector $x\in\WZ$ are indexed by $\N$. The seminorms that define its norm are indexed by
\[
 \Gamma=\{\mathsf c_k:k\in\N\}\mathbin{\dot\cup}\{\mathsf a_d:d\in D\},
 \qquad D=\{2^{4j}:j\geq6\}.
\]
In the order on $\Gamma$, the $(2k-1)$st and $2k$th entries are $\mathsf c_k$ and $\mathsf a_{2^{4(k+5)}}$, respectively. Write $P_I$ for restriction to an interval $I$ of $\N$ and $Q_A$ for restriction to $A\subseteq\Gamma$. In both cases the remaining coordinates are set to zero. Write
\begin{equation}\label{cubes:norm}
 \Psi(x)_{\mathsf c_k}=\abs{x(k)},\qquad
 \Psi(x)_{\mathsf a_d}=\rho_d(x),\qquad
 \norm{x}^2=\norm{\Psi(x)}_2^2
   =\norm{x}_{\ell_2}^2+\sum_{d\in D}\rho_d(x)^2.
\end{equation}
The seminorm $\rho_d$ is defined by chains of length $d$ with weight $r_d=d^{-1/4}$. Let $\boldsymbol r$ be zero at the $\mathsf c_k$ and equal to $r_d$ at $\mathsf a_d$. We shall use
\begin{equation}\label{cubes:r}
 \norm{\boldsymbol r}_2\leq\norm{\boldsymbol r}_1
 =\sum_{j\geq6}2^{-j}=\frac1{32}.
\end{equation}

\emph{Groups.}
For each label $h\in\N$, the family $\mathcal C_h$ of \cite[Definition~2.3]{WangZhu} consists of nonnegative, finitely supported unit vectors in $\ell_2(\Gamma)$. By \cite[Proposition~2.4]{WangZhu},
\begin{equation}\label{cubes:orthogonal}
 \langle c,c'\rangle\leq2^{-\min(h,h')}
 \quad(c\in\mathcal C_h,\ c'\in\mathcal C_{h'},\ h\ne h').
\end{equation}
The rational coefficient vectors allowed at label $h$ form
\[
 \mathcal A_h=
 \{\alpha\in c_{00}(\Gamma,\mathbb Q):
       \norm{\alpha}_2\leq1,\ \abs{\alpha}\leq2c
       \text{ for some }c\in\mathcal C_h\}.
\]
All inequalities between vectors on $\Gamma$ are coordinatewise.
A group $G$ consists of a label $h_G$, a vector $\alpha_G\in\mathcal A_{h_G}$ and a finitely supported rational functional $b_\gamma$ on $c_{00}(\N)$ for each $\gamma\in\supp\alpha_G$. We require
\[
 g_G=\sum_{\gamma\in\supp\alpha_G}\alpha_G(\gamma)b_\gamma\ne0
 \qquad\text{and put}\qquad
 \supp G=\supp g_G .
\]
The component functionals $b_\gamma$ may have overlapping supports.

\emph{Chains.}
The groups in a $d$-chain have successive supports in $\N$. Its first label lies in an infinite set $H_d$ with $\min H_d\ge d$. Subsequent labels are prescribed by
\[
 h_{G_{j+1}}=\sigma(d,G_1,\ldots,G_j) \qquad (1\le j<d).
\]
The $H_d$ are pairwise disjoint. The coding map $\sigma$ is injective, takes values outside their union and exceeds $d$, all preceding labels and every coordinate in the preceding supports. Thus a label determines the length of the chain, its own position and all preceding groups \cite[Lemma~4.3]{WangZhu}. In particular, two chains with a common label agree up to, but possibly excluding, the last position at which their labels coincide.

\emph{Admissibility.}
The recursive rule of \cite[Definition~4.4]{WangZhu} starts with $\mathcal F_d(0)=\{0\}$ for every $d\in D$. At stage $n$ the available components are
\[
 \mathcal B_{\mathsf c_k}(n)=\{t e_k^*:t\in\mathbb Q,\ \abs{t}\le1\},
 \qquad
 \mathcal B_{\mathsf a_d}(n)=\operatorname{aco}_{\mathbb Q}\mathcal F_d(n),
\]
where $\operatorname{aco}_{\mathbb Q}$ denotes the rational absolutely convex hull. Adjoin to $\mathcal F_d(n)$ all tests
\begin{equation}\label{cubes:test}
 P_I^*\left(r_d\sum_{j=1}^d g_{G_j}\right)
\end{equation}
over intervals $I$ and $d$-chains whose components are available at stage $n$. This gives $\mathcal F_d(n+1)$. Set $\mathcal B_\gamma=\bigcup_n\mathcal B_\gamma(n)$. A group or chain is admissible if its components are available at a finite stage. The sets increase with $n$, so finitely many admissible groups are available at a common stage.

The seminorm $\rho_d(x)$ is the supremum of $\abs{f(x)}$ over $f\in\bigcup_n\mathcal F_d(n)$. Every $P_I$ is contractive and, for each admissible group $G$, \cite[(4.2), (4.9)]{WangZhu} give
\begin{equation}\label{cubes:group}
 \norm{\alpha_G}_\infty\leq2^{-h_G},\qquad
 \abs{g_G(P_Ix)}
   \leq\langle\abs{\alpha_G},\Psi(x)\rangle
   \leq\norm{x}.
\end{equation}
Moreover, if $x$ is supported on a finite interval $I$, then
\begin{equation}\label{cubes:component}
 \sup\{b(x):b\in\mathcal B_\gamma,
                    \operatorname{supp}b\subseteq I\}
       =\Psi(x)_\gamma.
\end{equation}
Indeed, the component sets are symmetric and stable under interval restrictions, since restricting a test simply intersects two intervals. This also follows from \cite[Lemma~7.2]{WangZhu}.

\subsection{Averages and the choice of a group}

We first isolate the information needed from the averaging argument of Wang and Zhu. For successive block pairs $(x_i,y_i)$, a single finite interval $I_i$ supports both $x_i$ and $y_i$, and $I_1<I_2<\cdots$.

\begin{lemma}[Averaging data from Wang--Zhu]\label{cubes:data}
Let $(x_i,y_i)$ be successive block pairs such that
\[
 \norm{x_i}=\norm{y_i}=1,\qquad
 \operatorname{dist}(y_i,\R x_i)\geq1,
\]
and let $I_i$ be successive finite intervals containing their supports.
After passing to a subsequence, there are successive finite intervals
$E_i\subset\Gamma$ and $b>0$ such that, for
$\xi_i=Q_{E_i}\Psi(x_i)$,
\begin{equation}\label{cubes:xi}
 4b\leq\norm{\xi_i}_2\leq1.
\end{equation}
These data are fixed independently of subsequent labels and tails.
For each $h\in\N$ and $0<\varepsilon_*<1/8$, every tail contains
finitely supported coefficients $u_i\geq0$, with $\sum_i u_i^2=1$,
and $c\in\mathcal C_h$ such that
\[
 z=\sum_i u_ix_i,\qquad \beta=\sum_i u_i\xi_i,\qquad \norm{z}\leq9,
\]
and there are nonnegative $\Delta,\Delta'\in\ell_2(\Gamma)$ with
\begin{align}
 \Psi(z)&\leq\sqrt2\,c+12\boldsymbol r+\Delta,
 &\beta&\leq\sqrt2\,c+\Delta',\label{cubes:average}\\
 \norm{\Delta'}_2&\leq2\varepsilon_*,
 &\norm{\Delta}_2+\norm{\Delta'}_2
       &\leq8\varepsilon_*+3/\sqrt{p_h},\label{cubes:average_error}
\end{align}
where the integers $p_h$ in \cite[(2.6)]{WangZhu} satisfy
$3/\sqrt{p_h}<2^{-h}$.
\end{lemma}

\begin{proof}
Apply \cite[Lemma~7.1]{WangZhu} with $B=\eta=1$ and evaluate its estimate at $(s,t)=(1,0)$ to obtain \eqref{cubes:xi}. Retain these intervals and the data of \cite[Corollary~7.3]{WangZhu} when applying \cite[Lemma~8.1]{WangZhu}. This gives the bound on $z$, the first inequality in \eqref{cubes:average} and \eqref{cubes:average_error}.

The estimate on $\beta$ follows from the normalization step in the proof of that lemma. Indeed, the successive probability vectors $\mu_i$ of \cite[(8.1)]{WangZhu} satisfy $\xi_i^2\le 2\mu_i$, and the choice of $c$ gives
\[
 \nu=\sum_i u_i^2\mu_i,\qquad
 \norm{\sqrt\nu-c}_2<\sqrt2\,\varepsilon_*.
\]
As the $E_i$ are disjoint, $\beta^2=\sum_i u_i^2\xi_i^2\le2\nu$. Thus the same error $\Delta'=\sqrt2(\sqrt\nu-c)_+$ used there satisfies $\beta\le\sqrt2\,c+\Delta'$.
\end{proof}

Fix the subsequence and the intervals in Lemma~\ref{cubes:data}. In \cite[Proposition~8.2]{WangZhu} the group is chosen to be small on $z$ and large on the corresponding average of the $y_i$. We need a group that takes a uniformly positive value on $z$ itself. The vector $\beta$ provides its coefficients.

\begin{lemma}\label{cubes:own_group}
There is $\kappa>0$ such that, for every label $h$ and every tail of
the fixed block pairs, there are coefficients $u_i\geq0$ of finite
support with $\sum_i u_i^2=1$ and an admissible group $G$ of label $h$
such that, with $z=\sum_i u_ix_i$ and $J$ the interval hull of the
$I_i$ for which $u_i>0$,
\begin{equation}\label{cubes:own_value}
 \norm{z}\leq9,\qquad
 \operatorname{supp}g_G\subseteq J,\qquad g_G(z)\geq\kappa.
\end{equation}
For every admissible group $G'$ with $h_{G'}\ne h$ and every interval
$I$, one also has
\begin{equation}\label{cubes:other_label}
 \abs{g_{G'}(P_Iz)}\leq5\,2^{-\min(h,h_{G'})}.
\end{equation}
\end{lemma}

\begin{proof}
Choose $0<\varepsilon_*<1/8$ so small that
\[
 2\varepsilon_*<4b^2,
 \qquad 8\varepsilon_*+3/\sqrt{p_h}<2^{-h},
\]
and use Lemma~\ref{cubes:data}. Disjointness of the $E_i$ gives
\[
 16b^2\leq\norm{\beta}_2^2
       =\sum_i u_i^2\norm{\xi_i}_2^2\leq1.
\]
Put $\widetilde\beta=\min(\beta,2c)$ coordinatewise. By
\eqref{cubes:average},
\[
 0\leq\beta-\widetilde\beta\leq\Delta',\qquad
 \norm{\beta-\widetilde\beta}_2\leq2\varepsilon_*.
\]
Consequently
\begin{equation}\label{cubes:positive_pairing}
 \langle\widetilde\beta,\beta\rangle
 \geq\norm{\beta}_2^2-
          \norm{\beta-\widetilde\beta}_2\norm{\beta}_2
 >12b^2.
\end{equation}

Each $\gamma\in\supp\widetilde\beta$ lies in a unique $E_i$ with $u_i>0$. By \eqref{cubes:component} choose $b_{\gamma,k}\in\mathcal B_\gamma$ supported on $I_i$ with $b_{\gamma,k}(x_i)\to\Psi(x_i)_\gamma$. Since the $I_i$ are disjoint,
\[
 b_{\gamma,k}(z)=u_i b_{\gamma,k}(x_i)\longrightarrow\beta(\gamma).
\]
Choose rational vectors $0\le\alpha_k\le\widetilde\beta$ tending to $\widetilde\beta$. They belong to $\mathcal A_h$ since $\norm{\alpha_k}_2\le1$ and $\alpha_k\le2c$. On the finite support of $\widetilde\beta$ we obtain
\[
 \sum_{\gamma}\alpha_k(\gamma)b_{\gamma,k}(z)
 \longrightarrow\langle\widetilde\beta,\beta\rangle.
\]
Choose $k$ so that the sum exceeds $8b^2$. The components are available at a common stage and the resulting functional is nonzero and supported on $J$. This gives \eqref{cubes:own_value} with $\kappa=8b^2$, independently of $h$ and the tail.

For the estimate at other labels, put $h'=h_{G'}$, $\alpha'=\alpha_{G'}$, and
choose $c'\in\mathcal C_{h'}$ with $\abs{\alpha'}\leq2c'$.
Equations \eqref{cubes:group}, \eqref{cubes:average},
\eqref{cubes:orthogonal} and \eqref{cubes:r} imply
\begin{align*}
 \abs{g_{G'}(P_Iz)}
 &\leq\sqrt2\langle\abs{\alpha'},c\rangle
       +12\norm{\alpha'}_\infty\norm{\boldsymbol r}_1
       +\norm{\Delta}_2\\
 &\leq2\sqrt2\,2^{-\min(h,h')}
       +\tfrac38\,2^{-h'}+2^{-h}
 \leq5\,2^{-\min(h,h')}.
\end{align*}
\end{proof}

\subsection{An estimate for all signed interval sums}

For $a=(a_1,\ldots,a_N)\in\R^N$, set
\[
 S_N(a)=\max_{1\leq k\leq l\leq N}
             \left|\sum_{j=k}^l a_j\right|.
\]

\begin{lemma}\label{cubes:intervals}
There is a constant $C<\infty$, independent of $N\in D$, such that
the span of every tail of the fixed sequence $(x_i)$ contains successive blocks
$w_1,\ldots,w_N$ satisfying
\begin{equation}\label{cubes:interval_estimate}
 r_NS_N(a)\leq\left\|\sum_{j=1}^N a_jw_j\right\|
 \leq C\bigl(\sqrt N\norm{a}_\infty+r_NS_N(a)\bigr)
 \qquad(a\in\R^N).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Choice of the chain.}
We use the coding recursion of \cite[Lemma~9.1]{WangZhu} with
Lemma~\ref{cubes:own_group} in place of their Proposition~8.2.
Choose $h_1\in H_N$ and put $R_0=N$.
After $h_j$ and $R_{j-1}$ have been fixed, apply
Lemma~\ref{cubes:own_group} sufficiently far out to obtain
$z_j,G_j$, with an interval $J_j$ after all preceding intervals and
$\min J_j\geq R_{j-1}$. Write
\[
 g_j=g_{G_j},\qquad w_j=\frac{z_j}{g_j(z_j)},\qquad M=9/\kappa.
\]
Then $\norm{w_j}\leq M$, $g_j(w_j)=1$, and the supports of both
$w_j$ and $g_j$ lie in $J_j$.
Choose $R_j>R_{j-1}$ so that
\begin{equation}\label{cubes:seminorm_tail}
 \left(\sum_{d\in D,\ d>R_j}\rho_d(w_j)^2\right)^{1/2}<1/N,
\end{equation}
and, if $j<N$, set $h_{j+1}=\sigma(N,G_1,\ldots,G_j)$.
All the finitely many groups are available at a common stage, so
$(G_j)_{j=1}^N$ is an admissible chain.

Restricting its functional to the interval $[\min J_k,\max J_l]$ gives $r_N\sum_{j=k}^l a_j$ on
$\sum_j a_jw_j$. This proves the lower estimate.

\emph{Splitting the blocks for each chain length.}
For the upper estimate, assume $\norm{a}_\infty\leq1$ and put
$w=\sum_j a_jw_j$, $w_F=\sum_{j\in F}a_jw_j$.
As in \cite[Lemma~9.2]{WangZhu}, partition the indices for each
$d\in D$. If $d\leq N$, put all indices in $\mathcal I_+(d)$. If $d>R_N$, put them all in $\mathcal I_-(d)$.
Otherwise let $s$ be determined by $R_{s-1}<d\leq R_s$ and put
\[
 \mathcal I_-(d)=\{1,\ldots,s-1\},\qquad
 \mathcal I_0(d)=\{s,s+1\}\cap\{1,\ldots,N\},\qquad
 \mathcal I_+(d)=\{s+2,\ldots,N\}.
\]
In the extreme cases the unassigned parts are empty. For $j\in\mathcal I_-(d)$ we have $d>R_j$, so Minkowski's inequality and \eqref{cubes:seminorm_tail} give
\begin{equation}\label{cubes:early}
 \left(\sum_{d\in D}\rho_d(w_{\mathcal I_-(d)})^2\right)^{1/2}
 \leq \sum_{j=1}^N\left(\sum_{\substack{d\in D\\d>R_j}}\rho_d(w_j)^2\right)^{1/2}
 \leq 1.
\end{equation}
At most two indices occur in the middle part for each $d$, whence
\begin{equation}\label{cubes:transition}
 \sum_{d\in D}\rho_d(w_{\mathcal I_0(d)})^2
 \leq2\sum_{j=1}^N\sum_{d\in D}\rho_d(w_j)^2\leq2NM^2.
\end{equation}

\emph{Testing the final part.}
The point of leaving two indices in the middle is that
\[
 h_j\ge N,\qquad h_j>\max\supp g_{j-1}\ge R_{j-2}\quad(j\ge2).
\]
Consequently $h_j\ge\max(d,N)$ whenever $j\in\mathcal I_+(d)$.
Fix $d$ and set $w'=w_{\mathcal I_+(d)}$. Test $P_Iw'$ on an admissible $d$-chain $(G'_t)_{t=1}^d$, writing $g'_t=g_{G'_t}$ and $h'_t=h_{G'_t}$. If no group meets $\supp(P_Iw')$, the test vanishes. Otherwise let $t_0$ be the first index for which the supports meet. Since $w'$ is a final interval projection of $w$, \eqref{cubes:group} gives
\[
 r_d\abs{g'_{t_0}(P_Iw')}\leq r_d\norm{w}.
\]
Every coordinate in $\supp w'$ is at least $N$, so for $t>t_0$ the coding gives $h'_t>\max\supp G'_{t_0}\ge N$. Also $h'_t\ge d$.

Expand the remaining terms over $t>t_0$ and $j\in\mathcal I_+(d)$. There are at most $Nd$ pairs with different labels. By \eqref{cubes:other_label} and $g_j(z_j)\geq\kappa$, their total absolute contribution, including the weight, is at most
\begin{equation}\label{cubes:mismatch}
 E_{d,N}:=5\kappa^{-1}Nd^{3/4}2^{-\max(d,N)}.
\end{equation}
Since $2\max(d,N)\ge d+N$ and $\sum_{d\ge1}d^2 2^{-d}=6$,
\begin{equation}\label{cubes:mismatch_sum}
 \sum_{d\in D}E_{d,N}^2
 \leq25\kappa^{-2}N^2 2^{-N}
               \sum_{d=1}^\infty d^2 2^{-d}
 \leq600\kappa^{-2}.
\end{equation}

\emph{Common labels.}
Here it is essential to sum with signs. If $h'_t=h_j$ for any remaining pair, the coding forces $d=N$ and $t=j$. In this case $\mathcal I_+(N)=\{1,\ldots,N\}$. Let $j_*$ be the largest such position. The contribution at $j_*$ before weighting has modulus at most $M$ by \eqref{cubes:group}. The label at $j_*$ determines the entire preceding chain, so the other matching pairs are precisely $(j,j)$ with $t_0<j<j_*$, and $g'_j=g_j$ there.

Among these positions the $j$ with $J_j\subseteq I$ form an interval of indices. Their signed contribution is
\[
 \sum_{\substack{t_0<j<j_*\\ J_j\subseteq I}}a_jg_j(w_j)
 =\sum_{\substack{t_0<j<j_*\\ J_j\subseteq I}}a_j,
\]
of modulus at most $S_N(a)$. At most two intervals $J_j$ meet $I$ without lying in it, each contributing at most $M$ in modulus. The others contribute zero. Taking the supremum over all tests gives
\begin{equation}\label{cubes:late}
 \rho_d(w_{\mathcal I_+(d)})
 \leq r_d\norm{w}+E_{d,N}
       +\mathbf1_{\{N\}}(d)r_N\bigl(S_N(a)+3M\bigr).
\end{equation}
This also holds when $\mathcal I_+(d)$ is empty.

The successive supports give $\norm{w}_{\ell_2}\leq M\sqrt N$.
Using subadditivity of each $\rho_d$ and Minkowski's inequality in $\ell_2(D)$, we combine \eqref{cubes:norm}, \eqref{cubes:early},
\eqref{cubes:transition}, \eqref{cubes:mismatch_sum} and
\eqref{cubes:late} to obtain
\[
 (1-\norm{\boldsymbol r}_2)\norm{w}
 \leq M(1+\sqrt2)\sqrt N+1+10\sqrt6/\kappa
          +r_N\bigl(S_N(a)+3M\bigr).
\]
Now $\norm{\boldsymbol r}_2\le 1/32$ and $M=9/\kappa$ is independent of $N$ and the tail. Rescaling the coefficients proves \eqref{cubes:interval_estimate}.
\end{proof}

\subsection{From interval sums to cubes}

\begin{proof}[Proof of Theorem~\ref{cubes:main}]
\emph{Uniform embeddings in block subspaces.}
First suppose that the subspace is generated by a normalized block
sequence $(v_i)$ of the bimonotone basis of $\mathfrak X$.
Pair consecutive terms, setting $x_i=v_{2i-1}$ and $y_i=v_{2i}$.
A contractive interval projection onto the interval hull of the support of $y_i$ gives
$\norm{y_i-tx_i}\geq1$ for every $t\in\R$.
The preceding lemmas therefore apply in this block subspace, with a
constant $C$ fixed before the dimension $m$ is chosen.

Given $m$, we have $r_N\sqrt N=N^{1/4}\to\infty$ along $D$. Choose $N\in D$ so large that
\[
 L=\left\lfloor\frac{N}{2m}\right\rfloor\geq1,
 \qquad r_NL\geq\sqrt N.
\]
For $t=(t_1,\ldots,t_m)$, form $a(t)\in\R^N$ by concatenating
$L$ copies of $t_1$, then $L$ copies of $-t_1$, then $L$ copies of
$t_2$, then $L$ copies of $-t_2$, and so on, followed by zeros.
The partial sums return to zero after each pair of runs and stay
between $-L\norm{t}_\infty$ and $L\norm{t}_\infty$. Every interval sum is a difference of two partial sums, and a single run detects a coefficient of largest modulus. Hence
\[
 L\norm{t}_\infty\leq S_N(a(t))\leq2L\norm{t}_\infty,
 \qquad\norm{a(t)}_\infty=\norm{t}_\infty.
\]
For the vectors of Lemma~\ref{cubes:intervals}, the linear map
\[
 V_mt=\frac1{r_NL}\sum_{j=1}^N a_j(t)w_j
\]
therefore satisfies
\[
 \norm{t}_\infty\leq\norm{V_mt}\leq3C\norm{t}_\infty.
\]

The columns of $V_m$ are successive blocks of $(v_i)$.

\emph{Improving the distortion.}
For this fixed sequence $(v_i)$ let $d(m)$ be the infimum of
\[
 \max_{\norm{t}_\infty\leq1}\left\|\sum_{j=1}^m t_j b_j\right\|
\]
over all successive normalized blocks $b_1,\ldots,b_m$ of $(v_i)$.
Each column of $V_m$ has norm at least one, so normalizing its columns amounts to precomposing with a diagonal contraction on $\ell_\infty^m$. Hence $1\leq d(m)\leq3C$ for all $m$. We claim that
\[
                         d(mn)\geq d(m)d(n).
\]
Split any $mn$ successive normalized blocks into $m$ successive groups of size $n$. In group $j$ choose a combination $c_j$ with coefficients of modulus at most one and $\norm{c_j}\geq d(n)$. Such a combination exists by compactness of the coefficient cube. The blocks $c_j/\norm{c_j}$ admit a combination with coefficients of modulus at most one and norm at least $d(m)$. Multiplying this last combination by $d(n)$ leaves all coefficients of the original blocks of modulus at most one. This proves the claim.

It follows that $d(m)^k\leq d(m^k)\leq3C$ for every $k$, so $d(m)=1$. Contractive interval projections give the required lower estimate for any successive normalized blocks.

\emph{Arbitrary subspaces.}
For a general infinite-dimensional closed subspace $E$ of $\WZ$, choose $\eta>0$ and numbers $\delta_i>0$ so that $\delta=\sum_i\delta_i<1/2$ and
\[
                  (1+\eta)(1+\delta)/(1-\delta)\leq1+\varepsilon.
\]
Successively choose unit vectors $y_i\in E$ vanishing on all
coordinates preceding the current interval, and truncate their
tails. After normalizing the truncations, this gives successive
normalized blocks $v_i$ with $\norm{y_i-v_i}<\delta_i$.
Such choices are possible because finitely many coordinate
conditions leave an infinite-dimensional subspace of $E$.

For a finite sum $v=\sum_i a_iv_i$, bimonotonicity gives
$\abs{a_i}\leq\norm{v}$ for every $i$. Thus the linear map
$Tv_i=y_i$ satisfies
\[
 \norm{Tv-v}\leq\sum_i\abs{a_i}\norm{y_i-v_i}
       \leq\delta\norm{v}.
\]
Writing $[v_i]$ and $[y_i]$ for the corresponding closed linear spans,
it extends to an isomorphism from $[v_i]$ onto $[y_i]\subseteq E$,
with lower bound $1-\delta$ and upper bound $1+\delta$.
Choose a block map $W_m:\ell_\infty^m\to[v_i]$ with lower bound one and upper bound $1+\eta$. Then $U_m=(1-\delta)^{-1}TW_m$ has the required bounds.
\end{proof}

\section{Weak limits of elementary tensors}\label{sec:consequences}

For Banach spaces $X,Z$ put
\[
             \calS(X,Z)=\{x\otimes z:x\in X,\ z\in Z\}\subset X\ptensor Z.
\]
Write $\operatorname{Seq}_w(A)$ for the set of weak limits of sequences in $A$. We first compute this set for the examples of Theorem~\ref{main:existence}. We then determine the full weak closure for arbitrary $X$ and $Z$.

\subsection{Sequential limits and the scalar character}
Let $Y$ be either example from Theorem~\ref{main:existence}. Write $\calS=\calS(Y,Y^*)$ and let $u\in Y\ptensor Y^*$ be the unique tensor representing the character $\chi$ of Theorem~\ref{criterion:scalar}.

\begin{theorem}\label{consequences:weak-tensors}
Suppose $y_n\rightharpoonup0$ in $Y$ and $f_n\rightharpoonup0$ in $Y^*$. Then $y_n\otimes f_n$ converges weakly if and only if $f_n(y_n)$ converges. If the scalar limit is $a$, the weak limit is $au$. Moreover,
\begin{equation}\label{eq:seq}
                  \operatorname{Seq}_w(\calS)=\calS+\F u.
\end{equation}
In particular, $u$ is a nonzero, nonelementary weak limit of elementary tensors with both factors weakly null.
\end{theorem}
\begin{proof}
The decomposition $T=\lambda I_Y+K$ gives
\[
            \langle T,y_n\otimes f_n\rangle
               =\lambda f_n(y_n)+f_n(Ky_n).
\]
The last term tends to zero since $(f_n)$ is bounded and $\norm{Ky_n}\to0$. Testing against $I_Y$ proves necessity. Conversely, if $f_n(y_n)\to a$, the right-hand side tends to $\lambda a=\langle T,au\rangle$ for every $T$.

To produce the limit $u$, choose a normalized basic sequence $(y_n)$ in $Y$. It is weakly null. Indeed, every subsequence has a weakly convergent further subsequence by reflexivity, and the coordinate functionals of the closed span all vanish on its limit. Extend these coordinate functionals by Hahn--Banach to a bounded sequence $(g_n)$ in $Y^*$. Pass to a subsequence on which $g_n\rightharpoonup g_0$, retaining the corresponding $y_n$. For each fixed $j$, biorthogonality gives $g_0(y_j)=0$. Thus $f_n=g_n-g_0$ is weakly null and $f_n(y_n)=1$. By the first assertion $y_n\otimes f_n\rightharpoonup u$. For $x\in Y$, $g\in Y^*$ and $a\in\F$ we now have
\[
                (x+y_n)\otimes(g+af_n)
                    \rightharpoonup x\otimes g+au,
\]
because each mixed term is weakly null. This proves $\calS+\F u\subseteq\operatorname{Seq}_w(\calS)$.

For the reverse inclusion suppose $x_n\otimes g_n\rightharpoonup v$. The products $\norm{x_n}\norm{g_n}$ are bounded. Rescale the two factors of each nonzero tensor by reciprocal positive scalars so that their norms agree, and write zero as $0\otimes0$. Both sequences are now bounded. Passing to a common subsequence, we have $x_n\rightharpoonup x$ and $g_n\rightharpoonup g$. Subtracting the mixed terms gives
\[
              (x_n-x)\otimes(g_n-g)\rightharpoonup v-x\otimes g.
\]
The first assertion identifies the limit as a multiple of $u$.

Finally, if $u=y\otimes f$, then testing it against the rank-one operators $T(x)=g(x)z$ gives $g(y)f(z)=0$ for all $g\in Y^*$ and $z\in Y$. This forces $u=0$, contrary to $\langle I_Y,u\rangle=1$.
\end{proof}

The weakly null factors producing $u$ give a negative answer to Rodr\'iguez and Rueda Zoca \cite[Question~3.9]{RodriguezRuedaZoca}. When either factor space has the AP, Petitjean \cite[Corollary~1.3 in the preprint]{Petitjean} proves that any such limit is zero.

\subsection{The full weak closure}

A weakly convergent sequence is bounded. To compute the full weak closure, we must allow approximating tensors whose norms have no prescribed bound. For the case of bounded sets under a separation hypothesis on compact operators, see Garc\'ia-Lirola et al.\ \cite[Theorem~2.3]{Garcia}. Here we use finite-dimensional interpolation. Let
\[
                   j\colon X\ptensor Z\longrightarrow X\etensor Z
\]
be the canonical contraction.

\begin{theorem}\label{thm:closure}
For any two Banach spaces $X,Z$ over $\F$,
\begin{equation}\label{eq:closure}
              \overline{\calS(X,Z)}^{\,w}=\calS(X,Z)+\ker j
                       \qquad\text{in }X\ptensor Z.
\end{equation}
Consequently, $\calS(X,Z)$ is weakly closed if and only if $j$ is injective.
\end{theorem}
\begin{proof}
\emph{The rank condition.}
For $v\in X\ptensor Z$ put $B_v(f,g)=\langle f\otimes g,v\rangle$ for $f\in X^*$ and $g\in Z^*$. By the definition of the injective norm, $jv=0$ exactly when $B_v=0$. Equivalently, $v$ annihilates every finite-rank map from $X$ to $Z^*$.

Every $2\times2$ minor of $B_v$ is a weakly continuous function of $v$ and vanishes on elementary tensors, as in Petitjean \cite[Lemma~1.1 in the preprint]{Petitjean}. Hence if $v$ is in the weak closure and $c=B_v(f_0,g_0)\ne0$, we have
\[
                 cB_v(f,g)=B_v(f,g_0)B_v(f_0,g)
                       \quad(f\in X^*,\ g\in Z^*).
\]
The slice maps are bounded on the projective product, so the vectors
$x_0=(I_X\otimes g_0)v\in X$ and $z_0=c^{-1}(f_0\otimes I_Z)v\in Z$ are well defined. The identity gives $v-x_0\otimes z_0\in\ker j$. If $B_v=0$ we simply use the zero tensor.

\smallskip\noindent
\emph{A linear independence argument.}
For the reverse inclusion we use a special case of Meshulam and \v{S}emrl \cite[Corollary~2.3]{Meshulam}. Suppose $A_1,\ldots,A_m\colon H\to G$ are linear maps between vector spaces over $\F$ and every nontrivial linear combination has infinite rank. Then some $h\in H$ makes $A_1h,\ldots,A_mh$ linearly independent.

Indeed, choose $h$ maximizing the dimension $r$ of their span. After an invertible change of the list, the first $r$ images are independent and the rest vanish. If $r<m$, then for every $k\in H$ and $t\in\F$,
\[
               A_1(h+tk)\wedge\cdots\wedge A_{r+1}(h+tk)=0.
\]
As $\F$ is infinite, the coefficient of $t$ vanishes. Since $A_{r+1}h=0$, this gives $A_1h\wedge\cdots\wedge A_rh\wedge A_{r+1}k=0$. The range of $A_{r+1}$ thus has dimension at most $r$, a contradiction.

\smallskip\noindent
\emph{Interpolation on a finite family of operators.}
Let $v=x_0\otimes z_0+w$ with $w\in\ker j$ and fix a finite-dimensional subspace $F\subseteq\LL(X,Z^*)=(X\ptensor Z)^*$. We shall find a single elementary tensor taking exactly the same values as $v$ on $F$. Let $F_0$ consist of the finite-rank members of $F$ and put
\[
             H=\bigcap_{T\in F_0}\ker T,\qquad W=F_0x_0\subseteq Z^* .
\]
The intersection can be taken over a basis of $F_0$, so $H$ has finite codimension. Also $W$ is finite dimensional. We seek $x\in x_0+H$ so that all linear relations among the $Tx$, $T\in F$, come from $F_0$.

Choose a basis $T_1,\ldots,T_m$ of a complement of $F_0$ in $F$. No nontrivial combination of the induced maps $H\to Z^*/W$ has finite rank. Indeed, lifting the range adds at most $\dim W$ dimensions, and extending the domain to $X$ adds at most $\dim(X/H)$ more. The corresponding operator would belong to $F_0$.

If $m>0$, the preceding argument gives $h\in H$ for which the $T_i h$ are independent modulo $W$. The exterior product of the cosets of the $T_i(x_0+th)$ is a polynomial in $t$ with nonzero leading coefficient. Choose $t$ at which it is nonzero and set $x=x_0+th$. If $m=0$, take $x=x_0$.

For $T\in F$, the equality $Tx=0$ now forces $T\in F_0$, since $F_0x=W$. Then $Tx_0=Tx=0$ and $\langle T,w\rangle=0$. Thus $\langle T,v\rangle=0$ and the rule
\[
                   Tx\longmapsto \langle T,v\rangle
\]
defines a linear functional on $Fx\subseteq Z^*$. Evaluations by elements of $Z$ separate points of the finite-dimensional space $Fx$ and hence exhaust its dual. Some $z\in Z$ therefore satisfies
\[
                \langle T,x\otimes z\rangle=(Tx)(z)=\langle T,v\rangle
                         \qquad(T\in F).
\]
Every basic weak neighborhood of $v$ is specified by finitely many operators, so this proves the reverse inclusion. Finally $\calS(X,Z)\cap\ker j=\{0\}$, which proves the assertion about weak closedness.
\end{proof}

For $X=Y$ and $Z=Y^*$ we have $\ker j=\approp(Y)^\perp$ in $Y\ptensor Y^*=\LL(Y)^*$, by reflexivity and the finite-rank characterization above. On the other hand $\KK(Y)^\perp=\F u$. Thus \eqref{eq:seq} and \eqref{eq:closure} agree exactly when $\approp(Y)=\KK(Y)$. Indeed, if the two closed ideals differ, Hahn--Banach gives an element of $\ker j$ outside $\F u$. It cannot belong to $\calS+\F u$, because $\calS\cap\ker j=\{0\}$.

\subsection{Absence of copies of \texorpdfstring{$\ell_1$}{l1}}

\begin{corollary}\label{consequences:no-lone}
There are infinite-dimensional reflexive real spaces $A,B$ such that $A\ptensor B$ contains no copy of $\ell_1$ and $\LL(A,B^*)$ contains a noncompact operator. One can require either that $A\ptensor B$ be reflexive or that $A$ and $B^*$ have Schauder bases.
\end{corollary}

\begin{proof}
For the first alternative take $A=Y$ over $\R$ and $B=Y^*$. Theorem~\ref{main:existence} gives reflexivity of $A\ptensor B$, so it cannot contain $\ell_1$.

For the second take $A=\WZ$ and $B=\WZ^*$. The Wang--Zhu basis is a basis of both $A$ and $B^*=A^{**}$ under the canonical identification. It gives the CAP on $A$. By Theorem~\ref{criterion:scalar} the separable space $V=A\ptensor B$ satisfies $V^{**}=J(V)\oplus\R\chi$. Thus $V^{**}$ is separable and so is $V^*$. A copy of $\ell_1$ in $V$ would, by Hahn--Banach, give a quotient of $V^*$ isomorphic to the nonseparable space $\ell_\infty$.

In both cases the canonical embedding $A\to B^*=A^{**}$ is noncompact.
\end{proof}

These examples answer both parts of \cite[Question~4.8]{RodriguezRuedaZoca} negatively. That question excludes only complemented copies of $\ell_1$. The example with the AP comes directly from the ambient Wang--Zhu space.

\section{Consequences for operators}\label{sec:operators}

\subsection{Arens regularity}

Daws \cite[Section~6]{Daws} asked whether Arens regularity of $\LL(E)$ forces $E$ to be superreflexive. Theorem~\ref{main:existence} gives a negative answer even when $\LL(E)$ is reflexive. Indeed, on a reflexive Banach algebra the two Arens products coincide, since both extend the original multiplication.

The distinction between these two hypotheses can already be seen in an example of Argyros and Motakis. To explain why, we first isolate the contribution of the Calkin algebra.

\begin{proposition}\label{prop:arens}
If $E$ is separable and reflexive, then $\LL(E)$ is Arens regular if and only if its Calkin algebra $\LL(E)/\KK(E)$ is Arens regular.
\end{proposition}
\begin{proof}
A Banach algebra $B$ is Arens regular if and only if, for every $\phi\in B^*$, the operator
\[
 D_\phi:B\longrightarrow B^*,\qquad (D_\phi S)(T)=\phi(ST)
\]
is weakly compact \cite[Proposition~6]{Daws}. Let $q$ be the quotient map onto the Calkin algebra. For every functional $\psi$ on the quotient,
\[
 D_{q^*\psi}=q^*D_\psi q.
\]
Thus $D_{q^*\psi}$ is weakly compact if and only if $D_\psi$ is. Indeed, $q$ maps the open unit ball onto the open unit ball, and $q^*$ is an isomorphism onto a weakly closed subspace.

By \eqref{criterion:sum}, every functional on $\LL(E)$ is the sum of a functional of the form $q^*\psi$ and one represented by a tensor in $E\ptensor E^*$. For an elementary tensor, $\phi(T)=f(Tx)$, the map $D_\phi$ factors through the reflexive space $E^*$ by
\[
 S\longmapsto S^*f,\qquad g\longmapsto [T\mapsto g(Tx)].
\]
The weakly compact operators form a norm-closed linear space and $\norm{D_\phi}\leq\norm{\phi}$. Approximation in the projective norm therefore gives weak compactness for every tensor functional.
\end{proof}

Take the real space $E$ associated with a well-founded tree in Argyros and Motakis \cite[Theorem~A]{ArgyrosMotakis}. It is reflexive and has a Schauder basis. It admits a spreading model equivalent to the unit vector basis of $c_0$. For every $m$ and $\varepsilon>0$, one can choose $m$ terms of the generating sequence that are $(1+\varepsilon)$-equivalent to the first $m$ terms of the model. Hence $E$ contains the spaces $\ell_\infty^m$ uniformly and cannot be superreflexive.

Every operator on $E$ is scalar plus strictly singular, and the product of any two strictly singular operators is compact. Consequently its Calkin algebra has the form $\R\mathbf 1\oplus M$ with $M^2=0$. For every functional $\psi$ on this algebra,
\[
 \psi\big((a\mathbf 1+m)(b\mathbf 1+n)\big)
 =ab\psi(\mathbf 1)+a\psi(n)+b\psi(m).
\]
It follows that $D_\psi$ has finite rank. Thus $\LL(E)$ is Arens regular by Proposition~\ref{prop:arens}, whereas the basis of $E$ rules out reflexivity of $\LL(E)$.

\subsection{Semigroups and power-bounded operators}

A Banach space has the \emph{Lotz property} if every strongly continuous semigroup on it is uniformly continuous. For $Y$ this follows from Ara\'ujo, Azevedo, Bezerra and Barbosa \cite[Theorem~1.2]{Lotz}, since $Y$ fails the CAP and its Calkin algebra is a field. The next proof uses only reflexivity of the space of operators.

\begin{proposition}\label{prop:lotz}
If $\LL(E)$ is reflexive, then $E$ has the Lotz property.
\end{proposition}
\begin{proof}
Let $(T(t))_{t\geq0}$ be a strongly continuous semigroup with generator $A$. Its averages
\[
 B_n x=n\int_0^{1/n}T(s)x\,ds
\]
converge strongly to $I_E$ and are uniformly bounded. Taking the difference quotient at zero gives
\[
 B_n E\subseteq D(A),\qquad AB_n=n\big(T(1/n)-I_E\big).
\]
By reflexivity a subsequence of $(B_n)$ converges weakly in $\LL(E)$. Evaluation against $x\in E$ and $f\in E^*$ identifies the limit as $I_E$. Mazur's lemma now gives a finite convex combination $B$ of the averages with $\norm{I_E-B}<1$. As $B$ is invertible and $BE\subseteq D(A)$, the generator is everywhere defined. It is bounded by the closed graph theorem, so the semigroup is uniformly continuous.
\end{proof}

\begin{proposition}\label{prop:peripheral}
Let $Y$ be as in Theorem~\ref{main:existence}. If $T=\lambda I_Y+K$ is power bounded, $K$ is compact and $\abs{\lambda}=1$, then $K$ has finite rank.
\end{proposition}
\begin{proof}
Put $S=\lambda^{-1}T$. By reflexivity of $\LL(Y)$ a subsequence of the bounded Ces\`aro means $M_n=n^{-1}\sum_{j=0}^{n-1}S^j$ converges weakly to an operator $P$. Since
\[
 \chi(M_n)=1,\qquad (I_Y-S)M_n=\frac{I_Y-S^n}{n}\longrightarrow 0
 \quad\text{in norm},
\]
we have $\chi(P)=1$ and $PY\subseteq\ker(I_Y-S)=\ker K$. Each $M_n$ fixes $\ker K$ pointwise, and hence so does $P$. Thus $P$ is a projection onto $\ker K$. The complementary projection $I_Y-P$ is compact and therefore has finite rank. The same holds for $K=K(I_Y-P)$.
\end{proof}

\begin{corollary}\label{cor:groups}
Every bounded strongly continuous group on the complex example $Y$ has generator $i\beta I_Y+F$ with $\beta\in\R$ and $F$ of finite rank.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:lotz} the generator is bounded, say $A=aI_Y+K$ with $K$ compact. Boundedness of $\chi(e^{tA})=e^{ta}$ for $t\in\R$ forces $a=i\beta$. For each $t>0$, $e^{tK}=e^{-it\beta}e^{tA}$ is power bounded and has scalar character one, so $e^{tK}-I_Y$ has finite rank by Proposition~\ref{prop:peripheral}. In the factorization
\[
               e^{tK}-I_Y=tK\int_0^1 e^{stK}\,ds
\]
the integral tends in norm to $I_Y$ as $t\downarrow 0$. It is therefore invertible for all sufficiently small $t>0$, and $K$ has finite rank.
\end{proof}

\begin{remark}
Ostrovskii asked whether there exists an infinite-dimensional Banach space on which every operator attains its norm \cite[Problem~A]{DantasJungMartin}. On $Y$ we can treat operators with $\norm{T}=\abs{\chi(T)}$. For $T\ne 0$ the contraction $T/\norm{T}$ satisfies Proposition~\ref{prop:peripheral}. Hence $T$ agrees with $\chi(T)I_Y$ on a finite-codimensional subspace and attains its norm at every unit vector in that subspace. The argument leaves open the case $\norm{T}>\abs{\chi(T)}$.
\end{remark}

\appendix

\section{A tensor separating the identity from compact operators}
\label{sec:trace}

We give a direct proof of the subspace result used in
Section~\ref{sec:existence}. It applies over either scalar field and requires
no reflexivity assumption. For any Banach space $Y$ we use the pairing
\[
 \langle T,y\otimes f\rangle=f(Ty),
 \qquad T\in\LL(Y),\quad y\in Y,\quad f\in Y^*,
\]
which satisfies $\abs{\langle T,u\rangle}\leq\norm{T}\norm{u}_\pi$ for
$u\in Y\ptensor Y^*$.

\begin{theorem}\label{trace:construction}
Let $E$ be a Banach space over $\F$. Suppose that for some $C\geq1$ and
every $m\geq1$ there is a linear map $U\colon\ell_\infty^m(\F)\to E$ with
\begin{equation}\label{trace:cubes}
 \norm{a}_\infty\leq\norm{Ua}\leq C\norm{a}_\infty
 \qquad(a\in\F^m).
\end{equation}
Then $E$ contains a closed, separable, infinite-dimensional subspace $Y$
admitting a tensor $u\in Y\ptensor Y^*$ such that
\begin{equation}\label{trace:separator}
 \langle I_Y,u\rangle=1,
 \qquad
 \langle K,u\rangle=0\quad(K\in\KK(Y)).
\end{equation}
Moreover, there are a compact set $D\subset Y$ and a number $\delta>0$
such that
\begin{equation}\label{trace:no-cap}
 \inf_{K\in\KK(Y)}\sup_{y\in D}\norm{y-Ky}\geq\delta.
\end{equation}
In particular, $Y$ fails the compact approximation property.
\end{theorem}

We follow the trace method of Enflo \cite{Enflo} and Davie \cite{Davie}.
The key is to join successive cubes in such a way that each coefficient
functional on $Y$ can be computed in either of two consecutive cubes.
This lets us compare two normalized traces in a single coordinate system,
as in Casazza, Garc\'ia and Johnson \cite[(2.2)--(2.6)]{Casazza}.
The diagonal terms then cancel exactly. The following lemma controls
the remaining terms by a summable sequence. Compare the Walsh matrices
in Guo, Sun and Sun \cite[Section~1.3 and Lemma~2.6]{Guo}.
For the underlying subspace problem see also Szankowski
\cite{Szankowski1978} and Allexandrov, Kutzarova and Plichko \cite{AKP}.

\begin{lemma}\label{trace:signs}
Set $d_n=2^n$, $m_n=2^{4n}$ and $\eta_n=2^{-n/4}$ for $n\geq0$.
For some $n_0\geq1$ there exist sign matrices
\[
 A_n=(a^n_{ji})\in\{-1,1\}^{m_n\times d_n},
 \qquad
 B_n=(b^n_{ji})\in\{-1,1\}^{m_n\times d_{n-1}}
 \qquad(n\geq n_0)
\]
with the following properties at every level $n\geq n_0$.
\begin{enumerate}
\item The columns of $[A_n\ B_n]$ are pairwise orthogonal in $\ell_2^{m_n}$.
\item For distinct rows $j,k$ at level $n$,
\begin{equation}\label{trace:row-bounds}
 \left|\frac1{d_n}\sum_{i=1}^{d_n}a^n_{ji}a^n_{ki}\right|\leq\eta_n,
 \qquad
 \left|\frac1{d_{n-1}}\sum_{i=1}^{d_{n-1}}b^n_{ji}b^n_{ki}\right|
 \leq\eta_n.
\end{equation}
\item For any row $j$ at level $n$ and any row $k$ at level $n+1$,
\begin{equation}\label{trace:cross-bound}
 \left|\frac1{d_n}\sum_{i=1}^{d_n}a^n_{ji}b^{n+1}_{ki}\right|
 \leq\eta_n.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Index the rows at level $n$ by $G_n=(\mathbb Z/2\mathbb Z)^{4n}$.
For every column of $[A_n\ B_n]$ choose a uniform $v\in G_n$ and
a symmetric random sign $\varepsilon$, independently across all choices
and levels. Take the column to be
\[
                  x\longmapsto\varepsilon(-1)^{x\cdot v},
                  \qquad x\in G_n.
\]
Distinct characters are orthogonal. The probability of a repeated $v$
at level $n$ is at most $\binom{d_n+d_{n-1}}2/m_n$.

For distinct rows $x,y\in G_n$ the product of their entries in one
column equals $(-1)^{(x-y)\cdot v}$, a symmetric sign since $x-y\ne0$.
Thus each average in \eqref{trace:row-bounds} is an average of independent
symmetric signs. The extra column signs $\varepsilon$ ensure the same
conclusion in \eqref{trace:cross-bound}, even when both rows are indexed
by the zero element of their respective groups.

For $d$ independent symmetric signs $\varepsilon_i$ and $t>0$,
\[
 \mathbb P\left(\left|d^{-1}\sum_{i=1}^d\varepsilon_i\right|>t\right)
 \leq2e^{-dt^2/2}.
\]
Indeed, apply Markov's inequality to $\exp(\pm t\sum_i\varepsilon_i)$
and use $\cosh t\leq e^{t^2/2}$. By the union bound, the probability
that at least one of the three properties fails at index $n$ is at most
\begin{equation}\label{trace:failure-probability}
 \frac{(d_n+d_{n-1})^2}{2m_n}
 +2\bigl(2m_n^2+m_nm_{n+1}\bigr)
   \exp\bigl(-d_{n-1}\eta_n^2/2\bigr).
\end{equation}
The first term is $O(2^{-2n})$ and $d_{n-1}\eta_n^2/2=2^{n/2-2}$,
so the bound is summable. Choose $n_0$ so that its sum over $n\geq n_0$
is less than one. With positive probability all the required properties
hold simultaneously.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trace:construction}]
\emph{Successive cubes.}
First, \eqref{trace:cubes} passes with the same constant to every closed
subspace $H\subset E$ of finite codimension $r$. Apply the hypothesis
in dimension $m(r+1)$ and partition the coordinates into $m$ sets of
size $r+1$. On each coordinate subspace the composition of $U$ with the
quotient map $E\to E/H$ has a nonzero kernel. Choose a vector of
supremum norm one in each of these kernels. Their supports are disjoint,
so they span an isometric copy of $\ell_\infty^m$ that $U$ maps into $H$.

Choose embeddings $U_n\colon\ell_\infty^{m_n}\to E$ satisfying
\eqref{trace:cubes} so that their ranges $E_n$ form a finite-dimensional
decomposition of
\[
             F=\overline{\operatorname{span}}\{E_n:n\geq n_0\}
\]
with partial sum projections of norm at most two. Indeed, once
$E_{n_0},\ldots,E_n$ have been chosen, compactness of the unit sphere
of their sum gives a finite set $\mathcal H_n\subset B_{E^*}$ with
\[
      \norm{x}\leq 2\max_{h\in\mathcal H_n}\abs{h(x)}
      \qquad (x\in E_{n_0}+\cdots+E_n).
\]
Choose $E_{n+1}$ in the common kernel of all the functionals selected
up to this stage. This is possible by the finite-codimension argument.
For $x$ in the initial sum and $y$ in the span of the later ranges we
obtain $\norm{x}\leq 2\norm{x+y}$. This proves directness and the
projection bound. The partial sums converge on $F$ by density.

The individual projections $Q_n\colon F\to E_n$ are differences of
successive partial sum projections. Hence
\begin{equation}\label{trace:block-projections}
 \norm{Q_n}\leq4,
 \qquad Q_nx\longrightarrow0\quad(x\in F).
\end{equation}
For $1\leq j\leq m_n$ set $h_{n,j}(x)=(U_n^{-1}Q_nx)_j$. We will use
both $\abs{h_{n,j}(x)}\leq\norm{Q_nx}$ and $\norm{h_{n,j}}\leq4$.

\smallskip
\noindent\emph{Two formulas for each coefficient.}
Write $A_n e_i$ and $B_{n+1}e_i$ for the $i$th columns of the matrices
in Lemma~\ref{trace:signs}. Define
\begin{equation}\label{trace:generators}
 \begin{aligned}
 z_{n,i}&=U_n A_n e_i+U_{n+1}B_{n+1}e_i
              &&(n\geq n_0,\ 1\leq i\leq d_n),\\
 Y&=\overline{\operatorname{span}}\{z_{n,i}:n\geq n_0,\ 1\leq i\leq d_n\}.
 \end{aligned}
\end{equation}
We have $\norm{z_{n,i}}\leq2C$. The following two averages agree on $Y$
and define a functional $f_{n,i}$ of norm at most four.
\begin{equation}\label{trace:two-formulas}
 f_{n,i}
 =\left.\frac1{m_n}\sum_{j=1}^{m_n}a^n_{ji}h_{n,j}\right|_Y
 =\left.\frac1{m_{n+1}}\sum_{j=1}^{m_{n+1}}b^{n+1}_{ji}h_{n+1,j}\right|_Y.
\end{equation}
Indeed, at level $n$ the first average extracts the $i$th column
coefficient of $A_n$ and annihilates all columns of $B_n$.
At level $n+1$ the second extracts the $i$th column coefficient of
$B_{n+1}$ and annihilates all columns of $A_{n+1}$. Thus both take
the value $\delta_{nr}\delta_{ik}$ on every $z_{r,k}$, by column
orthogonality and the normalization of the averages. This proves
\eqref{trace:two-formulas} by density. The resulting biorthogonal
system shows that the separable space $Y$ is infinite-dimensional.

\smallskip
\noindent\emph{Convergence of the normalized traces.}
Set
\begin{equation}\label{trace:tensors}
 u_n=\frac1{d_n}\sum_{i=1}^{d_n}z_{n,i}\otimes f_{n,i},
 \qquad
 \beta_n(T)=\langle T,u_n\rangle
 \quad(T\in\LL(Y)).
\end{equation}
Biorthogonality gives $\beta_n(I_Y)=1$. For $K\in\KK(Y)$ the first
formula in \eqref{trace:two-formulas} gives
\begin{equation}\label{trace:compact-traces}
 \abs{\beta_n(K)}
 \leq\max_{1\leq i\leq d_n}\norm{Q_n Kz_{n,i}}
 \leq\sup_{y\in 2CB_Y}\norm{Q_n Ky}\longrightarrow0.
\end{equation}
Here we view $Y$ as a subspace of $F$. By \eqref{trace:block-projections}
the convergence $Q_nx\to0$ is uniform on the relatively compact set
$K(2CB_Y)$. This is where compactness of $K$ enters the proof.

It remains to show convergence of $u_n$ in projective norm. For $n>n_0$
use the first formula in \eqref{trace:two-formulas} for $u_n$ and the
second for $u_{n-1}$. Both now involve only coordinate functionals from
level $n$. Collecting terms yields
\begin{equation}\label{trace:telescope}
 \begin{aligned}
 u_n-u_{n-1}
 &=\frac1{m_n}\sum_{j=1}^{m_n}w_{n,j}\otimes(h_{n,j}|_Y),\\
 w_{n,j}
 &=\frac1{d_n}\sum_{i=1}^{d_n}a^n_{ji}z_{n,i}
  -\frac1{d_{n-1}}\sum_{i=1}^{d_{n-1}}b^n_{ji}z_{n-1,i}.
 \end{aligned}
\end{equation}
Only the blocks $n-1,n,n+1$ occur in $w_{n,j}$. In the middle block,
\[
 h_{n,k}(w_{n,j})
   =\frac1{d_n}\sum_{i=1}^{d_n}a^n_{ji}a^n_{ki}
    -\frac1{d_{n-1}}\sum_{i=1}^{d_{n-1}}b^n_{ji}b^n_{ki}.
\]
When $k=j$ the two averages are both one. For $k\ne j$ their difference
has modulus at most $2\eta_n$ by \eqref{trace:row-bounds}.
In the two outer blocks the coordinates are, up to sign, the averages
in \eqref{trace:cross-bound} at indices $n-1$ and $n$, respectively.
By \eqref{trace:cubes}, the triangle inequality and $\norm{h_{n,j}}\leq4$,
\begin{equation}\label{trace:small-differences}
 \norm{w_{n,j}}
 \leq C(\eta_{n-1}+3\eta_n)\leq5C\eta_n,
 \qquad
 \norm{u_n-u_{n-1}}_\pi\leq20C\eta_n.
\end{equation}
Since $\sum_n\eta_n<\infty$, the sequence $(u_n)$ converges in
$Y\ptensor Y^*$ to a tensor $u$. Passing to the limit in
$\beta_n(I_Y)=1$ and \eqref{trace:compact-traces} proves
\eqref{trace:separator}.

\smallskip
\noindent\emph{A compact set witnessing failure of the CAP.}
Split the decay $2^{-n/4}$ in \eqref{trace:small-differences} into two
factors of $2^{-n/8}$. One ensures compactness of the set
\begin{equation}\label{trace:compact-set}
 D=\{0\}\cup\{z_{n_0,i}:1\leq i\leq d_{n_0}\}
   \cup\{2^{n/8}w_{n,j}:n>n_0,\ 1\leq j\leq m_n\},
\end{equation}
since each level is finite and $\norm{2^{n/8}w_{n,j}}\leq5C2^{-n/8}$.
The other gives a summable bound for the differences of the traces.
Indeed, writing $p_D(T)=\sup_{y\in D}\norm{Ty}$, we obtain from
\eqref{trace:tensors} and \eqref{trace:telescope}
\[
 \abs{\beta_{n_0}(T)}\leq4p_D(T),
 \qquad
 \abs{\beta_n(T)-\beta_{n-1}(T)}\leq4\,2^{-n/8}p_D(T)
 \quad(n>n_0).
\]
Summing and passing to the limit gives
\begin{equation}\label{trace:compact-continuity}
 \abs{\langle T,u\rangle}
 \leq4\left(1+\sum_{n>n_0}2^{-n/8}\right)p_D(T).
\end{equation}
For $T=I_Y-K$ with $K\in\KK(Y)$ the left-hand side is one by
\eqref{trace:separator}. Thus \eqref{trace:no-cap} holds with
\[
 \delta=\left[4\left(1+\sum_{n>n_0}2^{-n/8}\right)\right]^{-1}.
 \qedhere
\]
\end{proof}

\bigskip
{\small\medskip\noindent\textbf{Acknowledgments.} Daniel Kmita was financed in part by the Coordena\c{c}\~ao de Aperfei\c{c}oamento de Pessoal de N\'ivel Superior---Brasil (CAPES)---Finance Code 001. Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par}

{\small\medskip\noindent\textbf{Use of artificial intelligence.} ChatGPT (OpenAI) assisted with literature searches, mathematical checks, drafting and editorial revision. Its contributions to the revision included developing the duality criterion in Section~\ref{sec:criterion}, the blocking argument in Section~\ref{cubes:section}, and the results and proofs on weak closure and operators in Sections~\ref{sec:consequences} and~\ref{sec:operators}.\par}

\phantomsection
\pdfbookmark[1]{References}{bib}

\bigskip
\noindent\begin{minipage}{\linewidth}\small
\textsc{Daniel Kmita}\\
Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
\href{mailto:danieljkm77@gmail.com}{\texttt{danieljkm77@gmail.com}}

\medskip
\textsc{Carlos Lizama}\\
Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
\href{mailto:carlos.lizama@usach.cl}{\texttt{carlos.lizama@usach.cl}}
\end{minipage}
\end{document}